\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.15in]{geometry}
\usepackage{booktabs,array,enumitem,tikz}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdfauthor={Sidhartha Mani and Pranjal Mittal},pdftitle={A linear bound for the rectangular Rota basis problem}}
\colorlet{ink}{black}
\colorlet{teal}{black!60}
\colorlet{lineblue}{black!35}
\setlist{nosep,leftmargin=1.9em,topsep=3pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\pos}[1]{\left[#1\right]_+}

\newcommand{\norm}[1]{\left\lVert#1\right\rVert_\infty}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexcite}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\term}[1]{\textbf{#1.}}
\newcommand{\repo}{https://github.com/cosecantai/rota-rectangular}
\title[A linear bound for the rectangular Rota basis problem]{A linear bound for the rectangular Rota basis problem}
\author{Sidhartha Mani}
\author{Pranjal Mittal}
\address{Coresource AI, Inc., San Francisco, CA, USA}
\email[S. Mani]{sid@coresource.ai}
\email[P. Mittal]{pranjal@coresource.ai}


\begin{document}
\begin{abstract}
Given $m$ bases of one rank-$r$ matroid, regard each basis as a color class and
distinguish occurrences of repeated elements. We prove that for $m\ge 36r$ all
$mr$ occurrences admit a partition into $m$ bases, each meeting every color
class at most once. This gives the exact number of parts in a range of the
generalized Rota basis conjecture. We express the problem as a family of
rank tests and use Sperner's lemma to satisfy them simultaneously. The main
step bounds how many cells can have tied choices by measuring, across
several scales, the ranks of nested flats. As a consequence, the square
problem holds whenever all $n$ input bases share at least $35n/36$ elements.
Both statements are formalized in Lean 4.
\end{abstract}
\maketitle

\section{The partition problem}\label{sec:intro}
Let $m,r$ be positive integers and let $B_1,\ldots,B_m$ be bases of a
rank-$r$ matroid. A label $x$ in row $i$ gives the occurrence $(i,x)$.
A set of occurrences is \emph{rainbow} if it contains at most one occurrence
from each row. It is a \emph{basis} if it has size $r$ and its labels have
rank $r$. In particular a basis cannot repeat a label.

\begin{theorem}\label{thm:main}
If $m\ge 36r$, the occurrences of $B_1,\ldots,B_m$ can be partitioned into
$m$ rainbow bases. The input bases may coincide or overlap arbitrarily.
\end{theorem}

Equivalently, one can place the occurrences in an $m\times m$ array, keeping
each in its prescribed row, so that each row and column has $r$ filled cells
and each column is a basis. We call $m$ the width. At $m=r$ the array is full
and the question is Rota's basis conjecture. The theorem gives no assertion
at that width. A contraction does give a square case.

\begin{corollary}\label{cor:core}
Suppose that $n$ bases of a rank-$n$ matroid have a set of $n-r$ elements in
common, where $0\le r\le n/36$. They can be permuted within their rows so that
all $n$ columns are bases.
\end{corollary}

\begin{center}
\begin{minipage}[c]{.405\linewidth}
\centering
\begin{tikzpicture}[x=.58cm,y=-.49cm, every node/.style={font=\small}]
\foreach \a/\b/\v in {1/1/a,1/2/b,2/2/c,2/3/a,3/3/d,3/4/b,4/4/c,4/1/d}{
 \fill[teal!11] (\b-.5,\a-.5) rectangle (\b+.5,\a+.5);
 \node[text=ink] at (\b,\a) {$\v$};}
\foreach \a/\v in {1/{a,b},2/{a,c},3/{b,d},4/{c,d}}{
 \node[left,text=ink] at (.43,\a) {$\{\v\}$};
 \node[text=teal,font=\sffamily\scriptsize] at (\a,0) {\a};}
\foreach \a in {.5,1.5,2.5,3.5,4.5}{
 \draw[lineblue,thin] (.5,\a)--(4.5,\a);
 \draw[lineblue,thin] (\a,.5)--(\a,4.5);}
\node[text=ink,font=\sffamily\scriptsize,left] at (.43,0) {Input};
\end{tikzpicture}
\end{minipage}%
\begin{minipage}[c]{.585\linewidth}
\small
\term{A small example} Take the uniform rank-two matroid on
$\{a,b,c,d\}$. Any two distinct labels form a basis. The two occurrences
of $a$ go to columns 1 and 3. Each column uses distinct rows and
distinct labels. This example at width four illustrates the arrangement
outside the sufficient bound in Theorem~\ref{thm:main}.
\end{minipage}
\end{center}
\noindent
The argument is existential. It uses neither a linear representation of the
matroid nor a choice of the occupied cells in advance.

This problem was suggested to us by Utkarsh
Gupta.

\subsection{Relation to other versions}
Arndt, Moseley, Pruhs and Zlatin \cite[Section 6.1, Conjecture 1]{ampz}
ask for a partition into $\max\{m,r\}$ rainbow independent sets and give a
polynomial-time construction with $m+r-1$ parts
\cite[Theorem 17]{ampz}. The two elementary lower bounds come from the
$mr$ occurrences, at most $r$ in a part, and the $r$ entries in one row,
at most one in a part. When $m\ge r$, equality forces every part to be a
basis. Theorem~\ref{thm:main} attains this bound for $m\ge 36r$.

The occurrence matroid introduced below lets us view the input as disjoint
color classes. The condition on rows is independence in a second matroid,
a partition matroid of capacity one on each row. Topological methods already
appear in bounds for coloring intersections of matroids, for instance in
Berger and Guo \cite{bg}. Our argument uses the given partition into bases
to compare all rows with one system of flats.

In these terms, write $\chi(\cdot)$ for the least number of independent
sets of a matroid, or of common independent sets of two matroids, that
cover the ground set. The occurrence matroid has $\chi=m$ and the
partition matroid of the rows has $\chi=r$. For any two matroids $M,N$
on one ground set, Aharoni, Berger, Jo\'o, Kotlar and Ziv
\cite[Theorem 1.2]{abjkz} prove $\chi(M\cap N)\le\chi(M)+\chi(N)-1$,
which again gives $m+r-1$ parts here. A conjecture attributed to Aharoni
and Berger \cite{ab} in \cite[Conjecture 1.11]{abjkz} predicts
$\chi(M\cap N)\le\max\{\chi(M),\chi(N)+1\}$. Theorem~\ref{thm:main}
confirms this prediction for our pairs of matroids when $m\ge 36r$.
Arndt, Moseley, Pruhs, Swamy and Zlatin \cite[Corollary 1.7]{ampsz}
give a randomized polynomial-time algorithm that covers the intersection
of two matroids by $(1+o(1))\max\{\chi(M),\chi(N)\}$ common independent
sets when this maximum grows faster than the logarithm of the size of
the ground set.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}p{.245\linewidth}p{.355\linewidth}p{.153\linewidth}p{.18\linewidth}@{}}
\toprule
\textbf{Result} & \textbf{Input} & \textbf{Width} & \textbf{Output}\\
\midrule
Arndt et al.\ \cite{ampz} & Any matroid on occurrences & All $m$ & $m+r-1$ independent sets\\[3pt]
Ercan \cite[Thm.\ B]{ercan} & Vector bases in characteristic $0$ or $q$ & $m\ge q-1$ & $m$ bases online\\[3pt]
Lin \cite[Thm.\ 1.1]{lin} & Split matroid, disjoint bases & $m\ge r$ & $m$ bases\\[3pt]
Lin \cite[Thm.\ 1.2]{lin} & $N$ or $N^*$ paving, arbitrary overlaps & $m\ge r$ & $m$ bases\\[3pt]
Theorem~\ref{thm:main} & Any matroid, arbitrary overlaps & $m\ge 36r$ & $m$ bases\\
\bottomrule
\end{tabular}
\end{center}
\noindent
All entries use every occurrence exactly once and have rainbow parts.
Ercan's theorem also gives online placement. Here $q$ is the first prime
greater than $r$, and $N$ is the simplification
of the restriction to the union of the input bases. Ercan also specifies
an incidence graph in advance and allows each basis to be placed on arrival.
Our choices may depend on the entire input.

In the square case Montgomery and Sauermann \cite{ms} give an asymptotically
tight packing and cover. Another relaxation duplicates each occurrence of
a square instance $k$ times before partitioning into $kr$ rainbow bases
with respect to the original rows, as in Lin \cite[Theorem 1.2]{lattice}
for $k\ge 2r^5$. Here increasing $m$ permits independently chosen rows
and there is no duplication of the given instance. In characteristic
zero, Ercan \cite[Theorem A]{cyclic} also allows fresh inputs at
width $m=kr$ for $k\ge\lceil r/2\rceil$. That theorem prescribes
cyclic destinations and makes every output transversal to the $r$
groups of inputs.

For the common-set corollary the restriction is on the intersection of
all rows. Schubr \cite{schubr} studies a different restriction, on the
number of rows that differ from a fixed basis. Neither restriction
implies the other. For example, in a uniform matroid all $n$ rows
can be distinct and share $n-1$ elements. Conversely, even one
exceptional row can be disjoint from the repeated basis.

Chow's rectangular problem uses $n$ color classes of size $b<n$
in rank $n$, and asks for $b$ rainbow bases. Lin's graphic
counterexamples \cite{chow} concern that formulation. Here every
color class already has full rank and the number of colors exceeds
the rank.

\subsection{Idea of the proof}
We first allow each cell to name at most one occurrence that could fill it.
An occurrence may have several such permissions. A rank test records a
possible obstruction to assigning occurrences to columns. It suffices to
choose permissions that rule out every obstruction.

We put a probability distribution on the tests. A cell can choose among
occurrences with a positive gap between a row value and a column value.
The scores vary continuously, even though their
maximizers may change abruptly. Only a unique positive maximizer gives
a permission. The sets on which a given permission is awarded are open.
A simplex argument will therefore suffice if at each distribution
some awarded permission hits a test in its support.

To rule out ties everywhere, we perturb the scores by algebraically
independent factors. Every tied cell then needs a parameter to explain its
tie. A global parameter count alone gives a weak bound when only a few
cells have positive scores. We compress the row and column values toward
a common center at a scale depending on the cell. A rank estimate bounds
the number of parameters needed at each scale in the aggregate.
A matching pairs each active cell with a parameter of at least
its scale, giving the final inequality.

\section{A finite family of rank tests}\label{sec:tests}

\subsection{The occurrence matroid}
Let $R_i=\{(i,x):x\in B_i\}$, let $E=\bigsqcup_iR_i$, and let $\pi$
forget the row index. Write $\rho(S)$ for the rank of $\pi(S)$ in the
original matroid for $S\subseteq E$. This is a matroid rank function.
Indeed the size bound and monotonicity are immediate, and submodularity
follows from
$\pi(S\cup T)=\pi(S)\cup\pi(T)$ and
$\pi(S\cap T)\subseteq\pi(S)\cap\pi(T)$.
Each $R_i$ is independent of size $r$, so $E$ is loopless and has rank $r$.
All further arguments concern this finite matroid.

Recall that the rank of a set is a nonnegative integer bounded by its
cardinality. Ranks are monotone and satisfy
$\rho(S)+\rho(T)\ge \rho(S\cup T)+\rho(S\cap T)$.
A set is independent if its rank is its size. Adding one element increases
rank by at most one. We write $\cl(S)$ for the elements whose addition to
$S$ leaves rank unchanged. Submodularity makes a zero increase persist
on supersets. Consequently $\cl$ is monotone, preserves rank and is
idempotent. A \emph{flat} is a closed set. Intersections of flats are flats,
and a strict inclusion between flats strictly increases rank.

\subsection{Choosing allowed cells}
Let $[m]=\{1,\ldots,m\}$. A \emph{permission} $(e,j)\in E\times[m]$
allows $e\in R_i$ to be placed in cell $(i,j)$. A choice is admissible
if it includes at most one permission for each cell. Write $P_j$ for
the occurrences permitted in column $j$.

Let $\mathcal A$ consist of all tuples $a=(U^a,F^a_1,\ldots,F^a_m)$
with $U^a\subseteq E$, each $F^a_j\subseteq E$, and
\begin{equation}\label{eq:deficit}
  |U^a|>\sum_{j=1}^m \rho(F^a_j).
\end{equation}
We call $a$ a \emph{test}. The finite set $\mathcal A$ is nonempty since a
singleton and $m$ empty sets give a test. A permission $(e,j)$
\emph{hits} $a$ when $e\in U^a\setminus F^a_j$.

\begin{lemma}\label{lem:rado}
An admissible choice permits a partition as in Theorem~\ref{thm:main} if
and only if it hits all tests.
\end{lemma}
\begin{proof}
If a test is missed, every member of $U^a$ assigned to column $j$
belongs to $F^a_j$. The available ranks sum to less than $|U^a|$.

Conversely, assume all tests are hit. For every $U\subseteq E$ we have
\begin{equation}\label{eq:rado}
 \sum_j \rho(U\cap P_j)\ge |U|.
\end{equation}
Otherwise $U$ together with $F_j=U\cap P_j$ gives a missed test.
Here is the finite selection argument underlying Rado's criterion
\cite{rado}. Among the families $Q_j\subseteq P_j$ that still satisfy
\eqref{eq:rado}, choose one minimizing $\sum_j|Q_j|$. Every occurrence
belongs to some $Q_j$ by the singleton inequality.

Suppose $e\in Q_i\cap Q_j$ for $i\ne j$. Let $Q^{(i)}$ denote the
family after deleting $e$ from $Q_i$ alone, and define $Q^{(j)}$
similarly. By minimality there are sets $U,V$, both containing $e$,
for which the corresponding rank sums fall short. Thus
\[
 \sum_k\left(\rho(U\cap Q^{(i)}_k)+\rho(V\cap Q^{(j)}_k)\right)
 \le |U|+|V|-2 .
\]
For each $k$, the two sets in the summand have union
$(U\cup V)\cap Q_k$. Their intersection contains
$((U\cap V)\setminus\{e\})\cap Q_k$. Submodularity, monotonicity and
the original inequalities for $Q$ bound the same sum below by
$|U\cup V|+|(U\cap V)\setminus\{e\}|=|U|+|V|-1$, a contradiction.

The $Q_j$ now partition $E$. Applying \eqref{eq:rado} to $E$ forces
$\sum_j\rho(Q_j)\ge mr$. Each rank is at most $r$ and each size
at least its rank. Thus every $Q_j$ is a basis of size $r$, and
admissibility makes it rainbow.
\end{proof}

\section{From local choices to simultaneous hits}\label{sec:local}
Write $\Delta$ for the probability simplex on $\mathcal A$. A distribution
$p\in\Delta$ is a vector of test weights $(p_a)_{a\in\mathcal A}$.

\begin{lemma}\label{lem:sperner}
For each test $a$ let $O_a$ be an open subset of $\Delta$.
Suppose that for every $p\in\Delta$ some $a$ satisfies $p_a>0$ and
$p\in O_a$. Then $\bigcap_a O_a$ is nonempty.
\end{lemma}
\begin{proof}
The sets $W_a=O_a\cap\{p:p_a>0\}$ form a finite open cover of the
compact simplex. Choose $\delta>0$ such that the relative ball of
radius $\delta$ about each $p$ lies in some $W_a$. Label $p$ by one
such $a$. Since $p_a>0$, every face receives labels only from that face.

For clarity we recall the parity proof of Sperner's lemma \cite{sperner}.
In dimension zero there is one labeled point. In dimension $d\ge1$ number
the labels $1,\ldots,d+1$. Count incidences of top simplices with facets
carrying all of $1,\ldots,d$. Interior facets contribute twice. A boundary
facet so labeled must lie opposite vertex $d+1$, where induction gives an
odd number. Each top simplex contributes once if fully labeled, twice if
it has the first $d$ labels but lacks the last, and zero otherwise. Hence
there is an odd number of fully labeled top simplices.

Use repeated barycentric subdivision. The simplices on barycenters of
nested nonempty faces triangulate each simplex by coning its subdivided
boundary to its barycenter, compatibly on common faces. The mesh contracts
by a factor at most $d/(d+1)$ per subdivision for $d\ge1$. Indeed, the
barycenter of the larger of two nested faces is a convex combination of
the smaller barycenter and the mean of the added vertices, with weight
at most $d/(d+1)$ on the latter. Subdivide until the mesh is less than
$\delta$ and take a fully labeled simplex. Each of its vertices lies
within $\delta$ of a vertex of every label $a$ and thus belongs to
every $O_a$. In dimension zero the assertion is immediate.
\end{proof}

\subsection{Values attached to flats}\label{sec:profiles}
For a nonnegative vector $w$ on $E$, write $W_t=\{e:w(e)\ge t\}$ and
$W_{>t}=\{e:w(e)>t\}$. We use the corresponding uppercase letter for
the threshold sets of other vectors as well. A \emph{flat profile} is a
nonnegative vector all of whose positive threshold sets are flats.
Finiteness implies that its strict thresholds at $t\ge0$ are flats too.

Closing every positive threshold of $w$ defines a flat profile $\bar w$
by $\{\bar w\ge t\}=\cl(W_t)$ for $t>0$. The sets are nested, constant
immediately to the left of and including each positive $t$, and eventually
empty since there are no loops. They therefore determine the vector
uniquely. We have $\bar w\ge w$ and
$\{\bar w>t\}=\cl(W_{>t})$ for $t\ge0$. Moreover
\begin{equation}\label{eq:lipschitz}
 \norm{\bar w-\bar w'}\le \norm{w-w'}.
\end{equation}
Indeed if the right side is $\epsilon$ then $W_t\subseteq W'_{t-\epsilon}$
for $t>\epsilon$, and closure preserves this inclusion. Interchanging
the two vectors gives the other inequality.

For a nonnegative $w$ put
\[
   f(w)=\int_0^\infty \rho(W_t)\,dt
       =\max_{I\text{ independent}}\sum_{e\in I}w(e).
\]
All threshold integrals in the proof integrate step functions with finite
support up to endpoints. For the equality, the threshold counts
$|I\cap W_t|$ are bounded by the ranks. Scanning elements in decreasing
weight order and accepting each rank increase attains the rank after each
complete block of equal weights, since rejected elements remain spanned.
Thus $f$ is convex, and $f(\bar w)=f(w)$ by rank preservation.

\subsection{Averages of deficient tests}
Fix $p\in\Delta$ and set
\[
 u(e)=\sum_{a:e\in U^a}p_a,\qquad
 v_j(e)=\sum_{a:e\in F^a_j}p_a,\qquad
 x_i=\overline{u\ind_{R_i}},\qquad y_j=\bar v_j .
\]
In defining $x_i$ we restrict to the row by setting all other coordinates
to zero \emph{before} closing. Put $U_i(t)=\{e\in R_i:u(e)\ge t\}$.
Then $X_{i,t}=\cl(U_i(t))$ for $t>0$ and $x_i=u$ on $R_i$, since
no subset of an independent row spans another member of that row.
All $x_i,y_j$ are continuous functions of $p$ with values in $[0,1]^E$.

The defects in \eqref{eq:deficit} are positive integers. Convexity gives
\begin{equation}\label{eq:h}
 h:=\sum_{e\in E}u(e)-\sum_j f(y_j)
 \ \ge\ \sum_{a\in\mathcal A}p_a
 \left(|U^a|-\sum_j\rho(F^a_j)\right)\ \ge\ 1 .
\end{equation}
For $e\in R_i$ the implication
\begin{equation}\label{eq:hit}
 x_i(e)>y_j(e)\quad\Longrightarrow\quad
 (e,j)\ \text{hits a test of positive $p$-weight}
\end{equation}
holds because $u(e)>v_j(e)$. We will award permissions only for
such strict gaps.

\section{A common center for the row and column profiles}\label{sec:center}
Write $[b]_+=\max\{b,0\}$ and define
\[
 M_{ij}=\max_{e\in R_i}\pos{x_i(e)-y_j(e)},\qquad
 L=\sum_{i,j} M_{ij},\qquad M_*=\max_{i,j}M_{ij}.
\]
We need both a bound on the single largest gap and a collective bound on
the deviation of the profiles from one center. For each cell define
\begin{align*}
 A_{ij}&=\int_0^\infty |U_i(t)\setminus Y_{j,t}|\,dt,\\
 B_{ij}&=\int_0^\infty \bigl(\rho(Y_{j,t})-|U_i(t)\cap Y_{j,t}|\bigr)\,dt .
\end{align*}
Both quantities are nonnegative by row independence. The first is the sum
of positive gaps on row $i$ against column $j$, and their difference is
$\sum_{e\in R_i}u(e)-f(y_j)$. Summing and applying \eqref{eq:h} yields
\begin{equation}\label{eq:AB}
 0\le\sum_{i,j}B_{ij}=\sum_{i,j} A_{ij}-mh
                  < \sum_{i,j} A_{ij}\le rL.
\end{equation}
In particular $L>0$.

\begin{lemma}\label{lem:peak}
For $m\ge36r$ we have
\[
 M_*<\frac{m+r}{m-1}\frac{L}{m}\le \frac{37}{35}\frac{L}{m}.
\]
\end{lemma}
\begin{proof}
For every $e\in E$, even outside row $i$, we claim
\[
 -B_{ij}\le x_i(e)-y_j(e)\le M_{ij}.
\]
For the upper bound, if $t>M_{ij}$ then
$U_i(t)\subseteq Y_{j,t-M_{ij}}$. The latter is a flat, so contains
$X_{i,t}$. For the lower bound consider $x_i(e)<t\le y_j(e)$.
Then $U_i(t)\cap Y_{j,t}$ is an independent subset of $Y_{j,t}$ which
does not span $e\in Y_{j,t}$. The integrand defining $B_{ij}$ is at
least one throughout that interval.

Choose $i,j,e$ attaining the positive maximum $M_*$. Interpolating from
$x_i(e)$ through $y_\ell(e)$ and $x_k(e)$ to $y_j(e)$ gives
\[
 M_*\le M_{i\ell}+B_{k\ell}+M_{kj}\qquad (k,\ell\in[m]).
\]
Sum over $k,\ell$. The sum of the $i$th row and $j$th column of the
matrix of maxima is at most $L+M_*$ because their intersection occurs
twice. By \eqref{eq:AB}, $m^2 M_*<m(L+M_*)+rL$. Rearranging proves
the first bound. Both $1$ and $r$ are at most $m/36$, giving the second.
\end{proof}

For flat profiles $x,c$ measure their discrepancy by
\begin{equation}\label{eq:discrepancy}
 d(x,c)=\int_0^\infty
 \bigl(\rho(X_t)+\rho(C_t)-2\rho(X_t\cap C_t)\bigr)\,dt.
\end{equation}
The two rank differences above the intersection will control two separate
kinds of changes of level. No metric property of $d$ will be used.

\begin{lemma}\label{lem:center}
There is a flat profile $c$, continuous in $p$, for which
\begin{equation}\label{eq:center}
 H:=\sum_i d(x_i,c)+\sum_j d(y_j,c)<\frac{6rL}{m}.
\end{equation}
It has at most $r$ distinct positive values.
\end{lemma}
\begin{proof}
Fix $t>0$ and suppress $t$ in $J_i(T)=\rho(T)+|U_i(t)|-2|T\cap U_i(t)|$.
The rows are disjoint as occurrences, so with $U=\bigcup_i U_i(t)$ the
sum $\sum_i J_i(T)$ differs by a constant from
\[
 q_U(T)=m\rho(T)-2|T\cap U| .
\]
Minimize this function over all subsets of $E$. By submodularity the union
and intersection of two minimizers are minimizers. The largest minimizer
$C(U)$ exists and is flat since closure cannot increase the objective.

For $U\subseteq U'$ write $C=C(U)$ and $C'=C(U')$. Then
\[
 q_U(C\cap C')+q_{U'}(C\cup C')\le q_U(C)+q_{U'}(C').
\]
Indeed, the rank terms obey this inequality by submodularity and the
contribution of the cardinality terms to the left minus the right is
$-2|(C\setminus C')\cap (U'\setminus U)|$. Minimality forces equality.
The largest-minimizer choice gives $C\subseteq C'$.

Thus $C_t=C(\bigcup_i U_i(t))$ defines a flat profile $c$. These sets
inherit the nesting and left constancy of the thresholds of $u$, and
$C(\varnothing)=\varnothing$ by looplessness. The inclusion under shifts
used for \eqref{eq:lipschitz} applies to $C(\cdot)$ as well. It gives
continuity of $c$ in $u$ and hence in $p$. Distinct positive values of a
flat profile yield strictly nested nonempty flats, whose ranks are distinct
integers in $[r]$.

To bound the discrepancy write
\[
 Q=\sum_{i,j}\int_0^\infty J_i(Y_{j,t})\,dt
   =\sum_{i,j}(A_{ij}+B_{ij})<2rL,\qquad
 D=\sum_i\int_0^\infty J_i(C_t)\,dt .
\]
Comparing the minimum at each $t$ with each $Y_{j,t}$ and averaging over
$j$ gives $D\le Q/m$. The row contribution to $H$ is at most $D$ because
$\rho(X_{i,t})=|U_i(t)|$ and $\rho(X_{i,t}\cap C_t)\ge |U_i(t)\cap C_t|$.
For the columns, every $i$ gives the estimate
\[
 \rho(Y_{j,t}\cap C_t)
 \ge |Y_{j,t}\cap U_i(t)|+|C_t\cap U_i(t)|-|U_i(t)|
\]
by counting inside the independent set $U_i(t)$. Hence the integrand
of $d(y_j,c)$ is bounded by $J_i(Y_{j,t})+J_i(C_t)$. Average over $i$,
integrate and sum over $j$. The column contribution is at most $Q/m+D$,
so $H\le Q/m+2D<6rL/m$.
\end{proof}

\section{Compressing levels at several scales}\label{sec:compression}
We now fix the common profile $c$ of Lemma~\ref{lem:center}. For a flat
profile $x$ and scale $s\ge0$ put
\begin{equation}\label{eq:z}
 z(x,s)=\overline{\max\{(x-s)_+,\min(c,x+s)\}} .
\end{equation}
First move each coordinate toward $c$ by at most $s$, then close all
thresholds. Minima, maxima and shifts act coordinatewise before closure.
By \eqref{eq:lipschitz}, $z$ depends continuously on $x,c,s$ and is
$1$-Lipschitz in $s$. As $z(x,0)=x$,
\begin{equation}\label{eq:close}
 \norm{z(x,s)-x}\le s.
\end{equation}
Call a distinct positive value of a vector a \emph{level}.

\begin{lemma}[Compression]\label{lem:compression}
Fix $x,c$ and a finite set of positive scales. At every such $s$ we can
express each coordinate of $z(x,s)$ as one of
\[
 0,\qquad s,\qquad \text{a level of }c,\qquad
 t-s\ \text{or}\ t+s\quad\text{for a level }t\text{ of }x.
\]
For each level $t$ of $x$ let $\lambda_t$ be the largest scale at which
the chosen expressions use $t$ in either of the last two forms, or zero
if there is no such use. The expressions can be chosen so that
\begin{equation}\label{eq:charges}
 \sum_t\lambda_t\le d(x,c).
\end{equation}
\end{lemma}

\begin{proof}
\term{Choose expressions}
Suppose $b>0$ occurs in $z(x,s)$. Its weak threshold strictly contains
its strict threshold. From \eqref{eq:z} these two flats are
\begin{align}
 \{z(x,s)\ge b\}&=\cl\bigl(X_{b+s}\cup(C_b\cap X_{b-s})\bigr),\label{eq:weak}\\
 \{z(x,s)> b\}&=\cl\bigl(X_{>b+s}\cup(C_{>b}\cap X_{>b-s})\bigr).\label{eq:strict}
\end{align}
For negative thresholds both types of threshold sets of a nonnegative
vector equal $E$. Zero coordinates of $z$ already have a permitted
expression. If $b=s$ or $b$ is a level of $c$, take that expression.
Otherwise $b-s\ne0$ and $C_b=C_{>b}$.

If the intersection inside \eqref{eq:weak} is larger than its counterpart
in \eqref{eq:strict}, take a witness $e$ in the difference. It belongs
to $C_b$ and has $x(e)=b-s=t>0$. Take the expression $b=t+s$.
This choice is valid even when $X_{b+s}$ also jumps. We only need a
witness for the scalar $b$, which we can use for every coordinate equal
to $b$.

If the intersections are equal, strict inclusion of the closures yields
an $e\in X_{b+s}$ outside
\begin{equation}\label{eq:minus}
 \cl\bigl(X_{>b+s}\cup(C_b\cap X_{b-s})\bigr).
\end{equation}
Indeed, if the latter flat contained all of $X_{b+s}$, the two closures
would agree. Now $x(e)=b+s=t$ and we take $b=t-s$.

\smallskip
\noindent\term{Retain one witness per level}
For each $t$ with $\lambda_t>0$ keep a single use with $s=\lambda_t$ and
its witness, breaking ties arbitrarily, even between signs. Give this
level the open interval between $t$ and $b$. We count how many of these
intervals cover an integration threshold $u>0$. Start from $S=X_u\cap C_u$
and treat the signs separately.

\smallskip
\noindent\emph{Minus sign.}
If $b=t-s<u<t$, the witness lies in $X_u$ and outside
$\cl(X_{>t}\cup S)$. This follows from \eqref{eq:minus} since
$C_u\subseteq C_b$ and $X_u\subseteq X_{b-s}$. Insert all such witnesses
over $S$ in decreasing order of $t$. Earlier witnesses have $x$-value
strictly above $t$, so each addition raises rank. Their number is at
most $\rho(X_u)-\rho(S)$.

\smallskip
\noindent\emph{Plus sign.}
If $t<u<t+s=b$, the witness lies in $C_u$ and outside $X_{>t}$.
The latter flat contains $S$ and, in decreasing order of $t$, all earlier
plus witnesses. Each addition again raises rank, now inside $C_u$.
There are at most $\rho(C_u)-\rho(S)$ of them.

\smallskip
\noindent
Adding these counts and integrating over $u$ gives \eqref{eq:charges} by
\eqref{eq:discrepancy}. The length counted for each used level is exactly
its largest scale. The argument needs no independence between the two
families of witnesses.
\end{proof}

\noindent\term{Example of a simultaneous jump}
Take the free matroid on two elements, $x=(1,3)$ and $c=(4,0)$. At
$s=1$ the two coordinates of $z$ both equal $2$. At $b=2$ both
$X_{b+s}$ and the intersection in \eqref{eq:weak} gain an element
relative to \eqref{eq:strict}. We can use $2=1+s$ for both coordinates.
At $s=2$ the compressed vector is $(3,1)$, with expressions $1+s$ and
$3-s$. Over these two scales, the level $1$ is used three times but
contributes only $2$ to the sum in \eqref{eq:charges}. The level $3$
contributes another $2$, and $d(x,c)=6$.

\section{Choosing continuous scores and breaking ties}\label{sec:ties}
We will choose one scale for each cell. These scales must be large enough
in sum to make ties expensive, but must also be determined by the
compressed values themselves.

\subsection{A scale determined by the cell}
For a fixed distribution $p$ set
\begin{equation}\label{eq:root}
 \psi_{ij}(s)=\max_{e\in R_i}\pos{z(x_i,s)(e)-z(y_j,s)(e)},\qquad
 3s_{ij}=\psi_{ij}(s_{ij}).
\end{equation}
Since $\psi_{ij}$ is $2$-Lipschitz and $\psi_{ij}(0)=M_{ij}$,
$3s-\psi_{ij}(s)$ is strictly increasing, is nonpositive at zero and
is nonnegative at $M_{ij}$. The unique root satisfies
\begin{equation}\label{eq:scales}
 M_{ij}/5\le s_{ij}\le M_{ij},
\end{equation}
using $3s_{ij}\ge M_{ij}-2s_{ij}$ for the lower bound. This also covers
$M_{ij}=0$. The root depends continuously on $p$, since all roots lie in
$[0,1]$ and joint continuity forces every subsequential limit to solve
the limiting equation.

For $e\in R_i$ put $s=s_{ij}$ and assign the permission $(e,j)$ the score
\begin{equation}\label{eq:score}
 b_{ej}=\pos{z(x_i,s)(e)-z(y_j,s)(e)-2s}.
\end{equation}
The largest score in the cell is $s$ by \eqref{eq:root}. A positive
score implies $x_i(e)>y_j(e)$ by the two estimates \eqref{eq:close}.
Thus it certifies a hit in \eqref{eq:hit}. The scores are continuous.

\subsection{Counting independent ratios}
For each permission $(e,j)$ fix a positive real multiplier $\alpha_{ej}$.
Choose all these numbers algebraically independent over $\mathbb Q$,
so that no nonzero polynomial with rational coefficients in them vanishes.
Such a finite family exists. At each step the field generated over
$\mathbb Q$ by the earlier choices is countable, so there are only
countably many roots of nonzero univariate polynomials over that field.
Choose a positive real outside them. Induction on the number of choices
proves independence by viewing a proposed polynomial relation as a
polynomial in the last variable.

\begin{lemma}\label{lem:parameters}
Take $k$ ratios of the multipliers from disjoint pairs of indices. If
all $k$ ratios are rational functions over $\mathbb Q$ of the same $N$
real parameters, evaluated where the denominators are nonzero, then $k\le N$.
\end{lemma}
\begin{proof}
Name the pairs $(u_i,v_i)$, so the $2k$ entries are algebraically
independent over $\mathbb Q$. Adjoin the $N$ parameters and then
$v_1,\ldots,v_k$ to $\mathbb Q$. The resulting field contains every
$u_i$ because it contains $v_i$ and $u_i/v_i$. Its transcendence
degree is therefore at least $2k$ and at most $N+k$. Hence $k\le N$.
No independence between the parameters and the multipliers is needed.
\end{proof}

\subsection{A cell with a strict maximum}
Write $T_{ej}=\alpha_{ej}b_{ej}$ for the perturbed scores.

\begin{lemma}\label{lem:strict}
If $m\ge36r$, then for every $p\in\Delta$ there is a cell in which the
largest perturbed score is positive and attained exactly once.
\end{lemma}
\begin{proof}
Fix $p$ and suppose no such cell exists. Every cell with $s_{ij}>0$
has a positive maximum, so choose two distinct occurrences $e,e'\in R_i$
tied there. Their ratio of multipliers satisfies
\begin{equation}\label{eq:ratio}
 \frac{\alpha_{ej}}{\alpha_{e'j}}=\frac{b_{e'j}}{b_{ej}} .
\end{equation}
Different cells use disjoint pairs of indices, since $e$ fixes its row
and the second index fixes the column.

\smallskip
\noindent\term{Eliminate the scales}
Apply Lemma~\ref{lem:compression} to each row profile $x_i$ at all its
positive cell scales and to each column profile $y_j$ at all its positive
cell scales. In a particular positive cell, each relevant compressed
coordinate has the form $A+ks$ with $s=s_{ij}$, $k\in\{-1,0,1\}$,
and $A$ zero or a level of the center or of the profile being compressed.
Choose an occurrence attaining the \emph{unperturbed} maximum in
\eqref{eq:root}. It need not be one of the two in \eqref{eq:ratio}.
If its compressed row and column values are $A+ks$ and $B+\ell s$, then
\[
   (3-k+\ell)s=A-B,\qquad 1\le 3-k+\ell\le5 .
\]
Thus the scale is a rational linear combination of levels used in that
cell. Both scores on the right in \eqref{eq:ratio} are positive, so
\eqref{eq:score} expresses their ratio as a rational function of these
levels and the ones used for the two tied choices. The choice of
expressions is pointwise. Neither those expressions nor the choice of
a maximizing occurrence has to vary continuously with $p$.

\smallskip
\noindent\term{Compare at every cutoff}
To each level of each row and column profile assign its largest scale
$\lambda_t$ from Lemma~\ref{lem:compression}. Their sum is at most $H$.
To each level of the center assign $s_*=\max_{i,j}s_{ij}$. This adds at
most $rs_*$. Values repeated in different profiles may be counted as
separate parameters, which only increases the bound.

For any $a\ge0$, every ratio selected in a cell with $s_{ij}>a$ is a
rational function of parameters assigned a scale greater than $a$.
This includes the levels used to eliminate $s_{ij}$ itself. Hence
Lemma~\ref{lem:parameters} gives
\[
 \#\{(i,j):s_{ij}>a\}
 \ \le\ \#\{\text{parameters assigned a scale greater than }a\}.
\]
Match every positive cell to a different parameter with assigned scale
at least its own. To see Hall's condition, take a nonempty set of cells
of minimum scale $s>0$. Use the last cutoff inequality with $a$ just
below $s$, above or equal to all parameter scales strictly below $s$.
Then at least as many parameters have scale at least $s$ as there are
cells in the set. All of them are available to a cell of minimum scale.
Summing over the matching
and using \eqref{eq:scales} gives
\begin{equation}\label{eq:budget}
   \frac{L}{5}\ \le\ \sum_{i,j}s_{ij}\ \le\ H+rs_* .
\end{equation}
But $s_*\le M_*$, so Lemmas~\ref{lem:peak} and \ref{lem:center} give
\begin{equation}\label{eq:contradiction}
 H+rs_* < \left(6+\frac{37}{35}\right)\frac{rL}{m}
       \le \frac{247}{1260} L < \frac{L}{5}.
\end{equation}
This contradicts \eqref{eq:budget} since $L>0$.
\end{proof}

\section{Assembling the partitions}\label{sec:finish}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
At $p$ award permission $(e,j)$, for $e\in R_i$, precisely when
\[
 T_{ej}(p)>0\quad\text{and}\quad T_{ej}(p)>T_{e'j}(p)
       \quad\text{for every }e'\in R_i\setminus\{e\}.
\]
These finitely many strict inequalities define an open set. They
permit at most one occurrence per cell, including when $r=1$.
For each $a$, let $O_a$ be the union of these open sets over
permissions hitting $a$. Lemma~\ref{lem:strict} gives a permission
at every $p$. Its positive score and \eqref{eq:hit} put $p$ in
$O_a$ for some $a$ with $p_a>0$.
Lemma~\ref{lem:sperner} gives a common point of the $O_a$. The
permissions there hit every test, so Lemma~\ref{lem:rado} supplies
the required partition.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:core}]
Choose a common set $K$ of size $n-r$. It is independent as a subset of
a row basis. In the contraction by $K$, with rank
$\rho_K(T)=\rho(T\cup K)-|K|$ on the remaining labels, the residual rows
are bases of rank $r$. When $r>0$ apply Theorem~\ref{thm:main} at width
$n$. Put each assigned occurrence in its own row and its assigned column.
If $r=0$ start with the empty array. In both cases each row and column
has exactly $r$ entries.

View the vacant cells as edges in a bipartite graph on the rows and
columns. Its degree everywhere is $d=n-r$. If $d>0$, the $d|S|$ edges
incident with a set $S$ of rows have at least $|S|$ distinct column
neighbors by the degree bound. Hall's theorem gives a perfect matching. Removing it reduces every
degree by one. Repeat to partition the vacant cells into $d$ perfect
matchings.

Use one matching for each label in $K$, always inserting its occurrence
from the corresponding row. This restores each row and adds $K$ once
to each column. The contraction formula gives rank $n$ in every column.
\end{proof}

\subsection*{Remarks}
The argument gives a sufficient factor of $36$ and does not address
optimality. The proof uses one fixed finite family of real perturbations
for all distributions and supplies no running-time guarantee.

\subsection*{Formal verification}
The \href{\repo}{Lean 4 development}, in Lean 4.36.0 with Mathlib v4.36.0,
proves both results. The theorem
\texttt{RotaRectangular.rectangularBases} is Theorem~\ref{thm:main}
and \texttt{RotaRectangular.commonCore} is Corollary~\ref{cor:core}.
The first proof enumerates each row, assigns every indexed occurrence
exactly once and checks both row and label injectivity within each basis.
The second proof includes zero residual rank. The formal argument
uses the open-cover lemma above, counts parameters in the algebraic
matroid over $\mathbb Q$, and constructs the final matchings.
The file \texttt{Audit.lean} restates both conclusions in Mathlib terms.
The only axioms reported are propositional extensionality, classical choice
and quotient soundness. The command \texttt{python3 scripts/verify.py}
reproduces these checks. The comparisons with earlier work in
Section~\ref{sec:intro} are outside this verification.

\subsection*{Use of AI tools}
The underlying argument and an initial review of it were generated by
cosecant.ai, an AI research agent. OpenAI Codex assisted with the
reconstruction of the argument, mathematical checks, the Lean
formalization, literature comparisons and the preparation of the manuscript.
The agent cosecant.ai is a product of Coresource AI, Inc., with which the
authors are affiliated.

\end{document}